\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array,enumitem,microtype,xcolor,fancyhdr}
\usepackage[textwidth=5.92in,textheight=8.55in,centering,headheight=16pt,headsep=18pt,footskip=27pt]{geometry}
\definecolor{ink}{HTML}{162E46}
\definecolor{sea}{HTML}{00665F}
\definecolor{stone}{HTML}{466172}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfdisplaydoctitle,bookmarksnumbered,bookmarksopen=false]{hyperref}
\hypersetup{pdftitle={Undecidable integral tensor rank with one variable entry},pdfauthor={},pdfsubject={Computability and multilinear algebra},pdfkeywords={integral tensor rank, Diophantine equations, undecidability, tensor powers}}
\pdftrailerid{}
\input{glyphtounicode}\pdfgentounicode=1
\setlist{itemsep=3pt,topsep=6pt,leftmargin=*}
\allowdisplaybreaks[2]
\renewcommand{\sectionmark}[1]{\markboth{Section \thesection}{}}

\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3.3ex \@plus -1ex \@minus -.2ex}{2.1ex \@plus .2ex}{\normalfont\Large\bfseries\color{ink}\raggedright}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-3.1ex\@plus -1ex \@minus -.2ex}{1.35ex \@plus .2ex}{\normalfont\large\bfseries\color{sea}\raggedright}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\Z_{(2)}}
\newcommand{\Rk}{\mathrm R}
\newcommand{\powr}[2]{{#1}^{[#2]}}
\newcommand{\boxp}{\boxtimes}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\ee}{\mathbf e}
\newcommand{\cP}{\mathcal P}
\newcommand{\cB}{\mathcal B}
\newcommand{\cF}{\mathcal F}
\newcommand{\cI}{\mathcal I}
\newcommand{\bT}{\mathbf T}
\newcommand{\bb}{\mathbf b}
\newcommand{\bw}{\mathbf w}
\newcommand{\bzero}{\mathbf 0}
\begin{document}
\thispagestyle{empty}
\begingroup
\setlength{\parindent}{0pt}
{\color{sea}\sffamily\bfseries\small COMPUTABILITY \quad / \quad MULTILINEAR ALGEBRA}
\hfill{\small December 2026}\par
\vspace{13pt}{\color{sea}\hrule height 1pt}\vspace{21pt}
{\color{ink}\fontsize{25}{30}\selectfont\bfseries
Undecidable integral tensor rank\\with one variable entry\par}
\vspace{20pt}
{\color{sea}\sffamily\bfseries Abstract}\par\medskip
We construct a family of three-way integer tensors of fixed dimensions with one variable entry and all other entries zero or one. Each matrix slice in the third direction and each axis-parallel line has at most two nonzero entries. All three flattenings have fixed integral left inverses. Deciding whether integral rank equals the number $r$ of third-direction slices is complete among computably enumerable problems, even for positive inputs.
\par\medskip
For a grouped product of $a$ members of the family the rank is exactly $r^a$ if every input has one-copy rank $r$ and exactly $r^a+1$ otherwise. Over every nonzero commutative local ring and every subring of the rationals strictly containing the integers the rank is always $r^a$. We construct an integral decomposition of length $r^a+1$ in time polynomial in the dense size of the product and the input bit lengths. We assign distinct denominator primes to columns of a triangular basis. One additional outer product makes the cleared columns generate the full slice lattice.
\par\medskip
More generally, every decomposition attaining the flattening bound recovers a tuple of witnesses for a prescribed computably enumerable relation, and every allowed tuple occurs. For one such family no computable function bounds the minimum factor height on successful inputs. We give polynomial-time tests for two cases at the split threshold. The first requires pairwise disjoint slice supports with all but one slice binary and simple. The second requires two split flattenings with $r$ columns each. In the second case equality at every prime implies equality over the integers.
\par\vfill
{\sffamily\small\color{sea}\bfseries MSC 2020}\quad {\small 03D25, 15A69, 11U05, 68Q17.}\par\smallskip
{\small\color{stone}Integral tensor rank, Diophantine representation, sparse tensors,\\
local rings, tensor powers, matrix completion.}\par
\endgroup
\clearpage
\tableofcontents
\bigskip

\noindent\textbf{Reading guide.}
Sections~\ref{sec:algebra}--\ref{sec:pivot} give the decision and witness arguments. The two complementary arithmetic constructions are in Sections~\ref{sec:base} and~\ref{sec:patch}. Section~\ref{sec:boundary} can be read immediately after Section~\ref{sec:algebra}. Section~\ref{sec:twofull} explains why the largest mode must be unique in our construction. Section~\ref{sec:universal} gives one choice of relation with all the computability consequences.

\bigskip
\noindent\textbf{Inputs to the proofs.}
The construction starts with any integer polynomial. We use Diophantine representation for the passage from enumerable relations to polynomials and the three-square theorem for explicit arithmetic lifts. Only the polynomial running time in Section~\ref{sec:twofull} uses polynomial factorization over the rationals. The tensor arguments are included in full.
\clearpage

\section{A rank gap that survives every power}\label{sec:intro}

Consider an integer tensor specified by listing its matrix slices. Suppose all but the first slice are already outer products of zero-one vectors. The first slice has just two nonzero entries, a $1$ and an integer $e$ in a different row and column. Splitting these entries gives a decomposition with one more term than there are slices. When can one save that term?

For each computably enumerable set of positive integers we give a fixed list for which precisely the inputs in that set save the term. No factors are prescribed, and the summands may have arbitrary signs. The question has an affirmative answer modulo every integer greater than one, over all nonzero commutative local rings, and after inverting any one prime. Over the integers the cost of failure is exactly one term through every tensor power.

\subsection{Definitions}
Rings in this paper are commutative with $1\ne0$. For a tensor $T$ of format $m\times n\times r$ over $D$, let $\Rk_D(T)$ be the minimum number of terms in
\[
 T=\sum_{\ell=1}^s x_\ell\otimes y_\ell\otimes z_\ell,\qquad
 (x_\ell,y_\ell,z_\ell)\in D^m\times D^n\times D^r.
\]
A simple matrix is an outer product $xy\tr$. Allowing zero terms does not affect a minimum. We use \emph{slice} for a matrix obtained by fixing the third index. A \emph{line} fixes two indices. The third flattening is the $mn\times r$ matrix whose columns are the vectorized slices in a fixed order. We call it split when it has a left inverse.

The grouped product $T\boxp U$ pairs corresponding indices. Its entry with indices $(i,i'),(j,j'),(k,k')$ is $T_{ijk}U_{i'j'k'}$. Its slices are Kronecker products of slices. Write $\powr{T}{a}$ for $a$ equal factors. Vectors in a decomposition of a grouped product may be arbitrary vectors in the three resulting spaces.

An affine family $T_0+eE$ will be called a pencil. A relation is computably enumerable (c.e.) if an algorithm lists exactly its elements, possibly with repetitions. Completeness refers to computable many-one reductions. Set $\N=\{0,1,\ldots\}$ and $\N_+=\N\setminus\{0\}$. Write $\Z[1/p]$ for the rationals with denominators powers of $p$ and $\A$ for the rationals with odd denominator. Subrings of $\Q$ are taken to contain $\Z$.

\subsection{Main results}
\begin{theorem}[Sparse one-entry representation]\label{thm:main}
Let $\cP\subseteq\N_+\times\Z^k$ be c.e. Write $\cP_e=\{\bb:(e,\bb)\in\cP\}$. There exist fixed $m,n,r$ with $r\ge2$ and a tensor
\[
 T(e)=T_0+eE,\qquad e\in\N_+,
\]
where $T_0$ is binary and vanishes at the single position of the coordinate tensor $E$, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each of the three flattenings, with the singled-out index labeling columns, has an integral left inverse independent of $e$. The first slice consists of a $1$ and the entry $e$ in distinct rows and columns. All other slices are binary simple matrices with at most two ones. Every line contains at most two nonzero entries.
\item For every $a\ge1$ and all $e_1,\ldots,e_a\ge1$, put
\[
 \bT=T(e_1)\boxp\cdots\boxp T(e_a),\quad
 N=r^a,\qquad \cB=\prod_{\nu=1}^a\cP_{e_\nu}.
\]
Then
\[
 \boxed{\displaystyle
 \Rk_\Z(\bT)=N+\begin{cases}0&\cB\ne\varnothing,\\
 1&\cB=\varnothing.\end{cases}}
\]
A decomposition with at most $N+1$ integral terms can be found in deterministic time polynomial in the dense product size and the input bit lengths, for the fixed pencil.
\item In every length-$N$ decomposition over $\Z$, exactly one matrix $x_\ell y_\ell\tr$ has a nonzero entry at a specified position. This entry is a sign. After sign normalization, fixed entries of its pivot column divided by two give an element of $\cB$. Every element of $\cB$ occurs.
\item $\Rk_D(\bT)=N$ for any $D$ in which some rational prime is a unit. This includes all semilocal rings, all rings of positive characteristic and every subring of $\Q$ properly containing $\Z$. Over any field the geometric border rank is also $N$.
\end{enumerate}
\end{theorem}

Taking the self-halting set, with indices shifted by one, gives the promised complete problem. Membership is enumerable by testing lists of $r$ integral terms. For \emph{each} fixed $a$, equality at $r^a$ for $\powr{T(e)}{a}$ has exactly the same input set. At the same time,
\[
 \lim_{a\to\infty}\Rk_\Z(\powr{T(e)}{a})^{1/a}=r
\]
uniformly in $e$, by the two consecutive possibilities. The restriction $e>0$ matters. At $e=0$ the first slice is itself simple.

\begin{theorem}[Disjoint supports]\label{thm:disjoint}
Given an integer tensor with split third flattening, assume all but one of its slices are nonzero binary simple matrices with pairwise disjoint supports. Assume the remaining slice vanishes on those supports. There is a deterministic polynomial-time algorithm deciding whether the integral rank equals the number of slices.
\end{theorem}

In this model, allowing a cell to occur in two fixed slices suffices for undecidability by Theorem~\ref{thm:main}. The exceptional slice in that construction remains disjoint from every fixed slice. Thus the threshold for overlap in this model is sharp.

A second polynomial test, Theorem~\ref{thm:twofull}, applies when one more mode has dimension $r$ and full flattening rank. In that case equality over every localization $\Z_{(p)}$ implies equality over $\Z$.

\subsection{Where the proof needs arithmetic}
First we build a module with a known basis, only one member of which need not be simple. A simple replacement whose designated entry is one represents a Diophantine solution. The difficulty is that the designated entries of a basis could include $3$ and $5$ and still contain no unit. We force all normalized rational solutions to coincide modulo two. This excludes two distinct nonzero pivots in an integral basis. We later exploit the possibility of two nonunit pivots when two is inverted.

Second, an arbitrary simple matrix in the grouped product need not respect the individual slots. We force a normalized one to split across the slots by linear identities with one factor held fixed.

Finally, multiplying the one-copy upper bounds gives only $(r+1)^a$. To get $N+1$, we construct a square system of $N$ simple columns which loses at most one column at any given prime. A change of the pivot-zero basis makes it possible to replace whichever column is lost by the same additional column.

\section{Relation to earlier work}\label{sec:prior}

\subsection{Decision problems}
The connection between bilinear evaluation and spaces spanned by rank-one matrices goes back at least to Brockett and Dobkin~\cite{BD}. Gonzalez and Ja'Ja'~\cite{GJ} studied bilinear computation with restricted constants. Our binary restriction concerns the given array. We allow arbitrary integral coefficients in a decomposition. H{\aa}stad~\cite{Hastad} established hardness over the rationals and NP-completeness over finite fields. Hillar and Lim~\cite{HL} studied hardness over the reals and complexes in a wider survey of tensor problems. These results concern variable formats.

Shitov~\cite[Theorems 2--3 and Corollary 4]{Shitov} proved undecidability of tensor rank over $\Z$ through equivalence with polynomial solvability over integral domains. His later discussion~\cite[\S3]{Remarks} explicitly treats the fixed-threshold issue. Thus neither integral undecidability nor the use of a fixed threshold is the distinction here.

Matrix completion is particularly relevant. See Buss, Frandsen and Shallit~\cite{BFS} on the complexity of linear algebra problems, Derksen~\cite{Derksen,Derksen2} on minimum rank and tensor rank, and Schaefer and \v{S}te\-fan\-ko\-vi\v{c}~\cite{SS} on existential theory and realization spaces. Over a field, a matrix together with $s$ independent simple directions has tensor rank $s$ plus the least matrix rank in the corresponding affine translate~\cite[Theorem 2 and Remark 3]{Derksen}. Over $\Z$ a primitive list of pivot values need not contain a unit. This is exactly where the proof in Section~\ref{sec:pivot} uses the arithmetic of the chosen equations.

\subsection{A one-parameter observation about Shitov's construction}
Even the restriction to one varying entry, taken alone, is close to the earlier theory. We record the following adaptation to make the comparison precise. It is independent of the proof of Theorem~\ref{thm:main}. Numbering here refers to the 2016 preprint~\cite{Shitov}.

Take a fixed polynomial system with a variable $x$ whose possible integral values form a nonempty c.e.-complete set. Arrange that no equation is the polynomial $x$ itself. In Definition 10 of~\cite{Shitov}, prescribe the formerly blank cell indexed by $(1,0,0)$ and $(x,1,0)$ to have value $e$. The dot product at that cell is $x$. Lemma 11 identifies three-term completions with solutions through the Gram matrix construction, so the new prescription forces precisely $x=e$. The distinguished identity submatrix remains prescribed.

For clarity, let $\tau$ be the number of remaining blanks. Use the filled matrix with blanks set to zero and the $\tau$ corresponding matrix units as slices. An integral three-term completion gives $\tau+3$ terms by adding the required corrections at the blanks. For the converse, project matrices onto the prescribed entries over $\Q$. In a decomposition the span of the matrix factors contains the $\tau$ independent units in the kernel. Its projected dimension is at least three since the prescribed identity matrix has rank three and the projected factors restrict there to matrices of rank at most one. Thus $\tau+3$ terms force independence over $\Q$ and projected dimension exactly three.

Choose three factors whose projections are independent. Expressing the projected data in this basis uses three nonzero coefficients by the identity submatrix. After scaling, their sum is a rational completion. Lemma 13 of~\cite{Shitov}, used over $\Q$, makes every factor with nonzero projection proportional to one of those three. Indeed the completion and agreement conditions on the enlarged mask imply the old conditions. Independence leaves exactly those three factors with nonzero projection. Taking their original integral coefficients from the first slice now gives a three-term integral completion. This proves the adaptation. A successful input and the rank-one difference between distinct inputs give an upper bound $\tau+4$ throughout.

Here the threshold $\tau+3$ exceeds the slice count $\tau+1$. Our question asks for equality at a split flattening, with sparse binary data, and controls every equality witness and every mixed power. For a different use of simple matrices in linear sections, Ganz~\cite{Ganz} studies complex border-rank hardness at a slice threshold. In our family every field already attains the threshold.

\subsection{Products and descent}
The behavior of rank under products is central to algebraic complexity. See Strassen~\cite{Strassen} on asymptotic spectra and Christandl, Jensen and Zuiddam~\cite{CJZ} on failures of multiplicativity. Here powers always group corresponding modes, even when the individual factors have different inputs.

Sheshadri~\cite[Theorem 4.1]{Sheshadri} gives a general formula for asymptotic tensor rank over a ring in terms of its localizations at maximal ideals. The proof uses the combination of decompositions after clearing denominators. For our family even a direct two-prime argument gives the asymptotic value. If $3^h\bT$ and $5^j\bT$ each have integral rank at most $N$, B\'ezout gives $\Rk_\Z(\bT)\le 2N$. Indeed multiply the third factors by the B\'ezout coefficients and concatenate the lists. We will produce these local decompositions. To replace $2N$ by $N+1$ we clear denominators separately for different columns, with one common additional column. Our proof of the power formula uses no asymptotic rank theorem.

\section{Split flattenings and simple bases}\label{sec:algebra}

Let $M$ be the flattening of $T$ and $W$ its column module, regarded as a module of matrices. A basis consisting of simple matrices will be called a simple basis. Write $E_{ij}=\ee_i\ee_j\tr$ for a matrix unit, with coordinate vectors in the appropriate spaces.

\begin{lemma}\label{lem:split}
If $M$ has $r$ columns and a left inverse, then $\Rk_D(T)\ge r$. In every decomposition of length $r$ the first-two-mode matrices form a basis of $W$. Conversely, any list of $s$ simple matrices whose span contains $W$ gives a decomposition of length at most $s$.
\end{lemma}
\begin{proof}
A decomposition gives $M=AY$ with the vectorized outer products in $A$ and the third factors as rows of $Y$. Reducing modulo a maximal ideal preserves the left inverse and proves the bound. At equality, if $LM=I$, the square matrix $Y$ satisfies $(LA)Y=I$. Its determinant is a unit, so it is invertible by the adjugate formula. Hence $A=MY^{-1}$. Conversely, take the coefficients expressing each slice in the given list as a column of $Y$.
\end{proof}

In particular a split flattening stays split over any coefficient ring obtained by scalar extension. The grouped product of split flattenings is split by the product of the left inverses, after indexing the rows appropriately. Its slice module is the tensor product of the individual slice modules inside the ambient matrix module.

\begin{example}[Why division is an issue]
Suppose a known basis of $W$ consists of $D_*$ and simple matrices $F_1,\ldots,F_{r-1}$. Let $\pi$ be the coefficient of $D_*$. Any simple $A$ with $\pi(A)=1$ replaces $D_*$ by a triangular change of basis. Conversely a simple basis has pivot values generating the unit ideal. Over a local ring at least one is a unit, by reduction modulo the maximal ideal. Over the integers even the unimodular matrix
\[
 \begin{pmatrix}3&5\\1&2\end{pmatrix}
\]
has no unit in its first row. In Section~\ref{sec:base} the distinction will occur for actual simple bases.
\end{example}

\section{Diophantine equations with a common residue}\label{sec:arith}

The two classical arithmetic inputs are the Davis--Putnam--Robinson--Matiyasevich theorem and Legendre's three-square theorem. We specify exactly the versions used. No effective height estimate for general Diophantine solutions is assumed.

By Diophantine representation~\cite{DPR,Mat,Davis,Poonen}, in the integer tuple formulation of~\cite[Theorem 6.4]{Poonen}, there is a polynomial $f$ with integer coefficients such that
\begin{equation}\label{eq:f}
 \bb\in\cP_e\quad\Longleftrightarrow\quad
 \exists\,\bw\in\Z^\ell\quad f(e,\bb,\bw)=0 .
\end{equation}
Indeed, view $\cP$ as a subset of $\Z^{1+k}$ with no points at nonpositive inputs. From here through Section~\ref{sec:patch} one can start with any polynomial $f$ and use \eqref{eq:f} to define the relation. Legendre's theorem says that a positive integer is a sum of three squares exactly when it is not of the form $4^j(8l+7)$ for nonnegative $j,l$ (see Ankeny~\cite{Ankeny}). We will use sufficiency only for residues $1,2,5,6$ modulo eight.

\subsection{Forcing divisibility at two}

Write $q(B,C,D)=B^2+C^2+D^2$. Reduction of an element of $\A$ modulo a power of two uses the inverse of its odd denominator.

\begin{lemma}\label{lem:three}
If three rational squares have sum in $\A$, each of their roots belongs to $\A$ and the sum is never $7$ modulo eight.
\end{lemma}
\begin{proof}
Otherwise choose the least positive $j$ making all three roots integral at two after multiplication by $2^j$. The new sum is zero modulo four, yet between one and three of the new roots are odd. This contradicts the square residues zero and one modulo four. The last assertion follows by adding three residues from $\{0,1,4\}$ modulo eight.
\end{proof}

Use a separate quadruple $(X,B,C,D)$ for each coordinate $x$ of $(\bb,\bw)$, with the equation
\begin{equation}\label{eq:store}
 q(B,C,D)=8+7X^2.
\end{equation}
The value to be read out is $x=X/2$. Dividing by four gives $q(B/2,C/2,D/2)=2+7x^2$. If $x\notin\A$, then $1/x\in 2\A$ and dividing again by $x^2$ gives a sum of three rational squares equal to $7+2/x^2$, which is $7$ modulo eight. This contradicts Lemma~\ref{lem:three}. Hence $x\in\A$ and all four stored entries belong to $2\A$.

Conversely each integer $x$ lifts to integral stored entries. The number $2+7x^2$ is $1,2$ or $6$ modulo eight, so choose a three-square representation and double the roots. More generally, if $x=a/b\in\A$ is in lowest terms, use $2b^2+7a^2$ and divide the roots by $b$ before doubling. The same residue test applies since $b$ is odd. This lift exists in any subring of $\Q$ containing $x$, since B\'ezout gives $1/b$ in that ring.

\subsection{An alternative branch with prescribed denominators}

Introduce five further coordinates $H,Y,U,V,W$ and impose
\begin{align}
 H^2&=2H,\label{eq:H}\\
 q(U,V,W)&=-17Y^2+16HY-2H^2.\label{eq:switch}
\end{align}
At a rational solution either $H=0$ or $H=2$. In the first case positivity forces $Y=U=V=W=0$. In the second case put $t=Y/2$. The sum of the squares of $U/2,V/2,W/2$ equals
\[
 F(t)=-17t^2+16t-2.
\]
If $t\notin\A$, then $F(t)/t^2=-17+16/t-2/t^2$ is $7$ modulo eight. Lemma~\ref{lem:three} excludes this and then puts all five coordinates in $2\A$. An integral solution on this branch would have $t\in\Z$ because $Y$ is an integer in $2\A$. But $F(t)<0$ for $t\le0$ and also for $t\ge1$. Thus no integral solution uses $H=2$.

\begin{lemma}\label{lem:odd}
For each odd prime $p$ there is a solution to \eqref{eq:H}--\eqref{eq:switch} with $H=2$ over $\Z[1/p]$, with $Y,U,V,W$ having denominators dividing $p$. For $p=3,5$ we can use
\[
 (Y,U,V,W)=(2,4,6,0)/p .
\]
For $p\ge7$ we can take $Y=(p-1)/p$.
\end{lemma}
\begin{proof}
Take $t=c/p$, where $c=(p-1)/2$ except that $c=1$ for $p=5$. The numerator
\[
 L_p=p^2 F(c/p)=-17c^2+16cp-2p^2
\]
is $13=2^2+3^2$ for $p=3,5$. When $c=(p-1)/2$, we have $4L_p=7p^2+2p-17>0$. Modulo eight, $L_p\equiv-c^2-2$ is $2,5$ or $6$. Choose a three-square representation, multiply its roots by $2/p$ and set $Y=2c/p$.
\end{proof}

\subsection{The full system}

Let $\mathbf X$ be the list of all $X$ in \eqref{eq:store}, in output and witness order. Choose $h$ at least the degree in these variables needed to clear denominators and put
\[
 G(e,\mathbf X)=2^h f(e,\mathbf X/2)\in\Z[e,\mathbf X].
\]
Adjoin just one equation to the preceding system,
\begin{equation}\label{eq:gate}
 (2-H)G(e,\mathbf X)=0 .
\end{equation}
All subsequent computations use the cleared polynomial. In particular we never introduce an unconstrained division wire.

\begin{proposition}\label{prop:system}
For fixed positive $e$ the system has the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Its integral solutions, projected to the output coordinates and divided by two, give exactly $\cP_e$.
\item At every rational solution all stored coordinates other than the external parameter belong to $2\A$. Consequently any fixed integer polynomial in the coordinates and $e$ belongs to $\A$ and has a residue modulo two depending only on $e$.
\item Over each $\Z[1/p]$ with $p$ odd the system has solutions for every prescribed integral output. For zero output we can choose the stored data other than the switch independently of both $e$ and $p$.
\end{enumerate}
\end{proposition}
\begin{proof}
Over $\Z$ we have $H=0$ and all stored coordinates are even. Equation~\eqref{eq:gate} becomes $2^{h+1}f=0$. Conversely any integral witness in \eqref{eq:f} lifts by \eqref{eq:store}, with the entire switch zero. This proves (a). The valuation calculations prove (b). For (c) choose $H=2$ as in Lemma~\ref{lem:odd}, lift the requested outputs and set the original witness variables to zero, lifting each zero by $(0,2,2,0)$. The last equation then holds independently of $f$.
\end{proof}

\begin{example}\label{ex:square}
For $b^2=e$ the last equation is $(2-H)(X^2-4e)=0$. At $e=9$ use $X=6$, $H=0$ and $q(B,C,D)=260=16^2+2^2$. At $e=2$ there is no integral solution, while $H=2$, $(Y,U,V,W)=(2,4,6,0)/3$ and $(X,B,C,D)=(0,2,2,0)$ work over $\Z[1/3]$. This small relation will serve to illustrate the distinction between a rational pivot and a unit integral pivot.
\end{example}

\section{Encoding the equations in two-entry slices}\label{sec:encode}

We now construct the tensor. The construction is uniform in the chosen polynomial. The parameter $e$ will appear in a single matrix entry. Matrix positions are called cells. All row and column labels refer to separate index sets, even where the same names are used on both sides.

\subsection{The exceptional slice and six equalities}

Start with rows $0,a,v,w,d$ and columns $0,b,u,f_*$, where $f_*$ is a column label. For a matrix $M$ write $\pi(M)=M_{00}$. Require
\begin{equation}\label{eq:exception}
 M_{ab}=eM_{00},\qquad D_e=E_{00}+eE_{ab}.
\end{equation}
Here $D_e$ denotes the first slice. Use the following six cell equalities, initially on the displayed rows and columns.
\begin{equation}\label{eq:anchors}
\begin{array}{lll}
 M_{a0}=M_{0u}, & M_{0b}=M_{v0}, & M_{w0}=M_{vu},\\
 M_{vb}=M_{wb}, & M_{d0}=M_{au}, & M_{0f_*}=M_{du}.
\end{array}
\end{equation}
All twelve positions are distinct and avoid both cells of $D_e$. Below we enlarge the supports of the equalities by cells which vanish on every normalized simple matrix.

A simple matrix is \emph{normalized} if its pivot is one. Its factors can then be written uniquely as $xy\tr$ with $x_0=y_0=1$. Indeed the original zeroth components are reciprocal units, and the desired factors are the zeroth column and the transpose of the zeroth row.

For now suppose $M=xy\tr$ is normalized over $\Q$. We have $x_a y_b=e$, $y_u=x_a$, $x_v=y_b$ and $x_w=x_v y_u=e$. The equality $M_{vb}=M_{wb}$ implies $x_v=x_w$ since $y_b\ne0$. Hence
\begin{equation}\label{eq:values}
 x_a=x_d=y_u=y_{f_*}=1,\qquad x_v=x_w=y_b=e .
\end{equation}
In particular $M_{vf_*}=e$ and $M_{df_*}=1$. The values in \eqref{eq:values} satisfy the six conditions over every ring. The converse uses cancellation and is only needed over $\Q$.

\subsection{Assigning disjoint cells to a circuit}

Use a finite arithmetic circuit with input variables for the stored coordinates, the input $e$ and the constant one. Implement \eqref{eq:store}--\eqref{eq:gate} by additions, subtractions, multiplications, copies and tests of equality to zero. Construct all integer constants from one. A wire means an input or the output of a gate. Every wire value before the zero tests is an integer polynomial in the inputs. Let $K\ge2$ bound their total degrees. Adjoin wires computing $Y^l$ successively for $2\le l\le K$. Make three distinct terminal copies $i,j,j'$ carrying
\begin{equation}\label{eq:terminal}
 Y^K,\quad Y^K,\quad Y^{K-1}
\end{equation}
respectively. They are never operands of subsequent gates. The degree bound is still $K$.

Add one row and one column per wire $l$. Impose the tie $M_{l0}=M_{0l}$. For a normalized simple matrix it makes $x_l=y_l$, the value of the wire. Each of the four cells
\begin{equation}\label{eq:linear}
 (l,u),\quad(l,f_*),\quad(a,l),\quad(d,l)
\end{equation}
now carries that value by \eqref{eq:values}. Tie the external input and the unit wire to $M_{vf_*}$ and $M_{df_*}$ respectively, using one of these linear cells for the wire in each equality. A product of two wires $l,k$ is read at $(l,k)$. In every other occurrence of a linear term use a fresh cell of \eqref{eq:linear}.

Here are precise conventions ensuring that there are enough cells. From the defining wire of a value, run a chain of copies, using a new copy for each operand occurrence, even in a square. Such a copy is in the equality with its predecessor, at most one equality with its successor, and at most one use as an operand or test. A defining wire has its own definition and at most one next copy. Thus at most three linear cells per wire suffice in addition to the tie. Product cells are all distinct. For the terminal copies in \eqref{eq:terminal} simply copy from distinct such operands. In particular $(i,j)$ and $(i,j')$ are unused. Construction of the copy chains does not increase the degree bound.

This gives a list of equations, including \eqref{eq:anchors} and the ties, each of the form
\begin{equation}\label{eq:signed}
 \sum_{(l,k)\in S}\epsilon_{lk}M_{lk}=0,\qquad
 \epsilon_{lk}\in\{-1,1\}.
\end{equation}
The supports $S$ are disjoint. They avoid $(0,0)$ and $(a,b)$. For instance, to express a sum, use three distinct linear cells with signs $+,+,-$. A zero test uses a single cell. Equation~\eqref{eq:exception} is kept separate throughout.

\subsection{Replacing signed equations by paths}\label{sec:paths}

The kernel of a signed equation on scattered cells need not have an evident simple basis. We insert extra cells to arrange that consecutive cells share a row or a column. Call the fresh rows and columns \emph{slack indices}. Require
\begin{equation}\label{eq:slack}
 M_{s0}=M_{0t}=0
\end{equation}
for every slack row $s$ and slack column $t$. In a normalized simple matrix every coordinate at a slack index is then zero.

Order the cells in each $S$ arbitrarily. Between successive original cells $(i_1,j_1)$ and $(i_2,j_2)$ insert the following lists. Every slack label in a new step is fresh.
\begin{itemize}
\item If $j_1,j_2\ne0$, use
\[
 (s,j_1),\quad (s,t),\quad (s',t),\quad(s',j_2).
\]
\item If both columns are zero, transpose the preceding rule. Both original row indices are then nonzero.
\item If $j_1\ne0$ and $j_2=0$, use
\[
 (s,j_1),\quad(s,t),\quad(i_2,t).
\]
Reverse this rule for the opposite case.
\end{itemize}
Choose the parity of each connecting length so that alternating signs on the whole path give the prescribed signs on its original cells. To change parity insert one further cell $(s'',j_1)$ on the first vertical step at nonzero column $j_1$, with a fresh row, or use the transpose or reversal of that insertion. No two inserted cells coincide, even if the original cells share an index. Each inserted cell contains a slack index, neither index is zero, and the index shared along an edge is always nonzero. Each support is thus a path of distinct cells in the order just defined. Only the listed adjacencies are used.

Replace \eqref{eq:signed} by its single longer alternating sum. At a normalized simple matrix all extra terms vanish by \eqref{eq:slack}. Reserve also a slack row $s_*$ and slack column $t_*$ used in no path. Impose \eqref{eq:slack} on them as well. All positions outside the paths, \eqref{eq:slack} and the exceptional pair are free, including slack positions. In particular the cells $(s_*,j)$ and $(i,t_*)$ are free for all $i,j\ne0$.

\begin{example}
Connecting an equality between cells $(i,0)$ and $(0,j)$ with $i,j\ne0$ gives the alternating sum on
\[
 (i,0),\quad(i,t),\quad(s,t),\quad(s,j),\quad(0,j)
\]
with one additional slack cell inserted to give opposite endpoint signs. On normalized simple matrices the resulting six-term equation reduces to $M_{i0}=M_{0j}$. Its kernel on those six coordinates has five two-entry generators.
\end{example}

\subsection{The actual list of slices}

Let $W(e)$ consist of matrices satisfying the exceptional equation, the slack zeros and the enlarged signed equations. Use the following ordered list as slices, with any one fixed ordering within each class.
\begin{enumerate}
\item $D_e$.
\item $E_{ij}$ for each free cell.
\item $E_{ij}+E_{kl}$ for each edge from $(i,j)$ to $(k,l)$ of a path.
\end{enumerate}
Denote the list after $D_e$ by $\cF$. Its span is independent of $e$.

\begin{lemma}\label{lem:list}
This list is a basis of $W(e)$ over every coefficient ring. Its coordinate functionals extend to the ambient space by integral linear formulas independent of $e$. The resulting tensor satisfies part \textup{(i)} of Theorem~\ref{thm:main}.
\end{lemma}
\begin{proof}
Read the coefficient of $D_e$ at $(0,0)$ and each free coefficient at its cell. On a path with $h$ cells let $m_i$ be their entries in order. Starting with $c_0=0$, compute $c_i=m_i-c_{i-1}$ for $1\le i<h$. These are the coefficients of consecutive edge sums. The last coordinate condition $m_h=c_{h-1}$ is precisely the alternating equation, also for $h=1$. These formulas give the promised left inverse. An edge sum is simple since the two entries share an index. A path cell occurs in at most two edge sums, and a free or exceptional cell occurs just once. The two remaining line directions are controlled by the support bound on each slice.

For the first flattening, read the entry in column $t_*$ of the slice $E_{i,t_*}$ for each $i\ne0$. As a functional on the row index this selects precisely $i$. Read column zero of $D_e$ to select row zero. For the second flattening use row $s_*$ of the slices $E_{s_*,j}$ for $j\ne0$ and row zero of $D_e$. These selections are fixed integral left inverses.
\end{proof}

\begin{proposition}[Normalized matrices]\label{prop:chart}
Over $\Q$ normalized simple matrices in $W(e)$ are in bijection with rational solutions of the full system in Proposition~\ref{prop:system}. Over any ring a solution gives such a matrix by \eqref{eq:values} and the gate evaluations. Over $\Z$ the bijection holds with integral solutions.
\end{proposition}
\begin{proof}
Take the zeroth column and row. The slack coordinates vanish, so we recover the original signed equations. The six equalities give \eqref{eq:values} over $\Q$. The ties and then the gate equations determine all other coordinates from a solution of the system. Conversely these assignments satisfy all equations over any ring. In an integral normalized matrix both factors so recovered are integral. If $e$ becomes zero in the ring, even $E_{00}$ is a normalized simple matrix, so we do not use the converse in arbitrary characteristic.
\end{proof}

\section{Recovering witnesses at the flattening bound}\label{sec:pivot}

\subsection{Rigidity in one slot}

The following calculation is why each wire has a tie to index zero. We work over $\Q$ and fix $e>0$.

\begin{lemma}\label{lem:rigid}
Let $xy\tr\in W(e)$ with $x_0=y_0=1$. If $hy\tr\in W(e)$ then $h=h_0x$. If $xg\tr\in W(e)$ then $g=g_0y$.
\end{lemma}
\begin{proof}
The slack zeros imply $h_s=0$ and $g_t=0$ at slack indices, using $y_0=x_0=1$. Thus the extra cells along the paths make no contribution.

For $hy\tr$, \eqref{eq:exception} says $h_a e=e h_0$, so $h_a=h_0$. The second, third and fifth equalities of \eqref{eq:anchors} give $h_v=e h_0$, $h_w=h_v$ and $h_d=h_a$. The wire ties imply $h_l=h_0 y_l=h_0 x_l$ for every wire $l$.

For $xg\tr$, the exceptional equation gives $g_b=e g_0$. The first and last anchor equalities give $g_u=g_0$ and $g_{f_*}=g_u$. Finally $g_l=x_l g_0=y_l g_0$.
\end{proof}

\begin{lemma}[Product of normalized points]\label{lem:slots}
Let $\mathcal W=\bigotimes_{\nu=1}^a W(e_\nu)$, viewed as a space of matrices with grouped indices. Its simple matrices with entry one at $(\bzero,\bzero)$ are exactly the products of normalized simple matrices from the individual slots. The factors are recovered by restricting all other indices to zero.
\end{lemma}
\begin{proof}
Write such a matrix as $FG\tr$ with $F_{\bzero}=G_{\bzero}=1$. Freeze all indices outside slot $\nu$ at zero to get $x_\nu y_\nu\tr$ with normalized factors. Every slice obtained by specifying arbitrary row and column indices outside this slot lies in $W(e_\nu)$, by linearity on pure products.

Keep the other column indices zero and fix the other row indices arbitrarily. The resulting matrix is $hy_\nu\tr$, so by Lemma~\ref{lem:rigid},
\[
 F_{i_1,\ldots,i_a}=(x_\nu)_{i_\nu}
 F_{i_1,\ldots,i_{\nu-1},0,i_{\nu+1},\ldots,i_a}.
\]
Apply this successively to all slots to obtain $F=\bigotimes_\nu x_\nu$. The other half of the lemma gives $G=\bigotimes_\nu y_\nu$. The converse follows by tensoring.
\end{proof}

The same two proofs work over rings where each $e_\nu$ is a nonzerodivisor. In that case $x_a y_b=e_\nu$ forces both factors to be nonzerodivisors in the anchor calculation. In particular, on this base the product assertion also holds for points over rings with nilpotents whenever the parameters remain regular.

\subsection{The unique pivot}

By Proposition~\ref{prop:system}, all normalized rational points of $W(e)$ have entries in $\A$ and the same reduction modulo two. Indeed this holds for the two vectors themselves, since each wire is now an integer polynomial in stored coordinates and $e$, and \eqref{eq:values} gives the other coordinates. Lemma~\ref{lem:slots} gives the identical assertion for $\mathcal W$ with the inputs fixed. Write $\pi$ for the grouped pivot functional.

\begin{proposition}\label{prop:unique}
Let $\Z\subseteq D\subseteq\A$. In any decomposition over $D$ of length $N$ precisely one matrix factor has nonzero pivot, and its pivot is a unit of $D$.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:split} gives a simple basis. It is independent in the ambient matrix space modulo two because the flattening splits and its basis change is invertible over $D$. Here the reduction map $D\to\F_2$ is restriction from $\A$.

For every matrix factor $M$ with $c=\pi(M)\ne0$, consider $M/c$ over $\Q$. This is a normalized simple matrix, so it is integral at two and reduces to the same matrix for all such $M$. Thus the reductions of all factors with nonzero pivot lie on a single line, including the possibility of a zero vector if $c$ reduces to zero. Independence leaves at most one. Their pivots generate the unit ideal since the module contains $\bigotimes_\nu D_{e_\nu}$ of pivot one. This proves both assertions.
\end{proof}

\begin{proof}[Proof of the equality criterion and Theorem~\ref{thm:main}\textup{(iii)}]
Over $\Z$ the unique nonzero pivot is $\pm1$. Divide its matrix by that sign. Taking its slot restrictions gives normalized integral points. Their zeroth columns contain the stored outputs $2\bb$ by Proposition~\ref{prop:chart} and Proposition~\ref{prop:system}. These positions are specified by the output wire labels in each slot and zeros elsewhere. Thus a length-$N$ decomposition gives an element of $\cB$.

Conversely choose any tuple in $\cB$ and lift it to solutions of the systems. In each slice basis replace $D_{e_\nu}$ by the resulting normalized simple matrix. Its coefficient at $D_{e_\nu}$ is one, so this is an integral basis change. The product of these bases supplies $N$ terms with the requested tuple. Lemma~\ref{lem:split} gives the lower bound.
\end{proof}

\begin{corollary}
If $\Z\subsetneq D\subseteq\A$, the same procedure of normalizing, restricting and dividing output entries by two gives exactly $(D^k)^a$ as its range.
\end{corollary}
\begin{proof}
A normalized factor has stored outputs in $D\cap 2\A=2D$. For this identity write a nonzero element as a reduced fraction with odd denominator. Its numerator is even and the reciprocal of its denominator lies in $D$. Conversely $D$ contains $1/p$ for some odd prime $p$ by the same reduced-fraction argument. Use the lifts after \eqref{eq:store} for arbitrary requested $D$-outputs and Lemma~\ref{lem:odd} for the switch. The triangular replacements again suffice.
\end{proof}

\section{What changes upon inverting a prime}\label{sec:base}

For odd $p$, Proposition~\ref{prop:system}(c) and the forward construction of Proposition~\ref{prop:chart} give a simple basis over $\Z[1/p]$. At $p=2$ there is a genuine obstacle to this argument. Every normalized rational point has coordinates in $\A$. Since
\[
 \A\cap\Z[1/2]=\Z,
\]
a normalized simple matrix over $\Z[1/2]$ would already give an integral one. Instead we construct a basis with two nonzero pivot values, both nonunits.

\begin{proposition}\label{prop:two}
Over $\Z[1/2]$ the one-slot module has a simple basis with two nonzero pivots. If $\cP_e=\varnothing$, every simple basis over this ring has at least two nonzero pivots.
\end{proposition}
\begin{proof}
Use the solutions with $p=3,5$ in Lemma~\ref{lem:odd}, setting the original output and witness variables to zero and lifting them identically. Call the normalized matrices $A_p=x_p y_p\tr$. All wire values have denominators dividing $p^K$ by the degree bound. Hence
\[
 C_p=(p^Kx_p)(p^K y_p)\tr
\]
is an integral simple matrix in $W(e)$. The three basis coordinates read at $(0,0),(i,j),(i,j')$ are literal entries because the last two cells are free units. By \eqref{eq:terminal} and $Y=2/p$ these coordinates of $C_p$ are
\[
 \big(p^{2K},\ 2^{2K},\ 2^{2K-1}p\big)\tr .
\]
Delete $D_e,E_{ij},E_{ij'}$ from the original list. We replace them by $C_3,C_5$ and a matrix $aE_{ij}+bE_{ij'}$, which is simple since the two cells share a row.

The determinant in the three vacated coordinates, as $a,b$ vary in $\Z$, ranges over the ideal generated by the two minors, up to signs,
\[
 2^{2K}(5^{2K}-3^{2K}),\qquad
 15\cdot 2^{2K-1}(5^{2K-1}-3^{2K-1}).
\]
The first difference is prime to $15$. Any common divisor of the two differences divides $2\cdot3^{2K-1}$ by subtracting five times the second difference from the first. It is prime to three. The gcd of the two minors is therefore a power of two. Choose $a,b$ by B\'ezout to make the determinant this gcd. The unchanged columns are coordinate vectors on the other rows of the basis change, so its determinant is a unit over $\Z[1/2]$.

If a simple basis had only one nonzero pivot, that value would generate the unit ideal. Dividing by it would give the excluded normalized integral point on a failing input.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(iv)}]
Whenever $p$ is a unit, the map from $\Z$ extends to $\Z[1/p]$. Extend each simple basis and tensor the results. Splitness gives equality, including when some input vanishes in the target ring. A semilocal ring has only finitely many maximal ideals, each containing at most one rational prime. Any prime outside this finite set is a unit. In positive characteristic every prime coprime to the characteristic is a unit. In a proper overring of $\Z$ in $\Q$, a reduced nonintegral fraction supplies the inverse of its denominator, hence of one prime divisor.

Over a field extend scalars to the algebraic closure. The set of flattenings of rank at most $N-1$ is closed by minors and contains every tensor of rank at most $N-1$. Our split flattening has rank $N$, so the geometric border rank is at least $N$. The actual decomposition gives the matching bound.
\end{proof}

\section{One extra term for arbitrary mixed products}\label{sec:patch}

It remains to give the integral upper bound in Theorem~\ref{thm:main}(ii). We work entirely with generators of the slice module. At one slot the two entries of $D_e$ can simply be split apart. For several slots we will use $N$ independent integral simple matrices with a finite-index span and one more integral simple matrix generating the quotient. The prime divisors of that index will be assigned individually.

\subsection{Preparing the pivot-zero basis}

For each slot $\nu$ use the normalized matrix
\[
 A_{\nu,p}=x_{\nu,p}y_{\nu,p}\tr
\]
from Lemma~\ref{lem:odd} at $e_\nu$, taking $(0,2,2,0)$ for all output and witness quadruples. At a given prime use the same choice of three squares in every slot. For $p\ge7$ sort the primes according to the residues of $Y,U,V,W$ modulo three. The denominators are units there. There are at most $81$ classes. For now fix an infinite class $\cI$, and write $L_\nu$ for the common reduction of $A_{\nu,p}$ for $p\in\cI$. This is well defined because all remaining coordinates are polynomial evaluations at fixed inputs and these residues.

\begin{lemma}\label{lem:dense}
For each slot there is an integral basis $\cF'_\nu$ of the pivot-zero submodule, consisting of simple matrices, in which every coefficient of
\[
 \overline{A_{\nu,5}}-L_\nu
\]
is nonzero modulo three. The bar denotes reduction modulo three.
\end{lemma}
\begin{proof}
The difference has pivot zero. In the original basis $\cF$ its coordinate at $E_{ij'}$ is nonzero. Indeed the two entries are the respective values of $Y^{2K-1}$ by \eqref{eq:terminal}. At five, $Y=2/5$ reduces to one. At primes $p\ge7$, $Y=(p-1)/p$ reduces to zero or minus one.

We specify a rooted tree on $\cF$. Each parent shares a common left factor with all its children or a common right factor with all of them. The choice of side may vary with the parent. Here an edge matrix is called horizontal if the two cells share a row, and vertical otherwise.
\begin{enumerate}
\item Give the root $E_{ij'}$ every other free unit of row $i$ and every horizontal edge matrix of that row as children. One of these children is $E_{i,t_*}$. Give $E_{i,t_*}$ all remaining units in column $t_*$ as children.
\item For each nonzero row $u\ne i$, attach to $E_{u,t_*}$ all horizontal edge matrices on that row and all as yet unattached free units of the row. In particular row $s_*$ now has its units at every nonzero column.
\item For every nonzero column $v$, attach to $E_{s_*,v}$ all vertical edge matrices in that column and any free unit in row zero at column $v$.
\end{enumerate}
All required units exist by the reservation of $s_*,t_*$. There is no free unit at $(0,0)$. The shared index along every path edge is nonzero, so the tree exhausts the basis. The exclusion of $i$ in the second step is essential. The root handles row $i$, leaving $E_{i,t_*}$ free to handle column $t_*$. Similarly $E_{s_*,t_*}$ handles row $s_*$ only, since there are no vertical edges or row-zero unit in column $t_*$.

Process from root to leaves. When the current coefficient $c$ at a parent $P$ is nonzero, replace its basis vector by
\[
 P+\sum_{Q\ \mathrm{child\ of}\ P} n_Q Q,\qquad n_Q\in\{0,1\}.
\]
Each child coefficient $c_Q$ becomes $c_Q-n_Qc$ modulo three. Take $n_Q=1$ exactly when $c_Q=0$. Only the parent's vector changes, so all vectors in this sum still have their original common factor at the time of use. The changed vector is simple, the integral change is unimodular, and no coefficient already secured is lost. Induction proves the lemma.
\end{proof}

The shear is auxiliary. The given tensor still has the original sparse slices.

\subsection{A triangular family of rational bases}

Take the product of the ordered bases $(D_{e_\nu},\cF'_\nu)$ as an integral reference basis. Index it by words $\alpha$ of length $a$, each letter being a choice from the corresponding list. The level $h_\alpha$ counts the letters $D_{e_\nu}$. Order by decreasing level, breaking ties arbitrarily. For each word of positive level choose a prime $p_\alpha\in\cI$, allowing repetitions temporarily. In that word replace every $D_{e_\nu}$ by $A_{\nu,p_\alpha}$, retaining the other letters. Denote the resulting simple matrix by $V_\alpha$ and take
\[
 B=\bigotimes_{\nu=1}^a A_{\nu,5}.
\]
At level zero $V_\alpha$ is just the reference matrix. The coordinate matrix $V$ of these columns is unit lower triangular with identity blocks on each level. Indeed a replaced letter differs from its reference letter by a pivot-zero matrix. Any changed term in the expansion thus belongs to a strictly lower level.

\begin{lemma}\label{lem:nonzero}
In $B=\sum_\alpha b_\alpha V_\alpha$, each $b_\alpha$ is a rational number with denominator prime to three and has nonzero residue modulo three. It depends only on prime choices at levels strictly greater than $h_\alpha$.
\end{lemma}
\begin{proof}
Forward substitution uses no division and gives
\[
 b_\alpha=B_\alpha-\sum_{h_\beta>h_\alpha}V_{\alpha\beta}b_\beta ,
\]
where $B_\alpha$ is a reference coordinate. Modulo three all the word-dependent choices become identical within each slot. Up to ordering, the reduced list is the product of the bases $(L_\nu,\overline{\cF'_\nu})$. In such a slot basis the coordinates of $\overline{A_{\nu,5}}$ are one followed by the nonzero coordinates from Lemma~\ref{lem:dense}. Each reduced $b_\alpha$ is a product of nonzero elements.
\end{proof}

For example, for two slots there is one word of level two. The next $2(r-1)$ coefficients are determined once its prime is chosen. Changing the prime for any of those words can affect the final $(r-1)^2$ coefficients but cannot change another level-one coefficient.

\subsection{Clearing columns and computing an integral right inverse}

Use integral simple columns
\[
 C_\alpha=p_\alpha^{2Kh_\alpha}V_\alpha\quad(h_\alpha>0),
 \qquad C_\alpha=V_\alpha\quad(h_\alpha=0),\qquad
 C_*=5^{2Ka}B .
\]
These are outer products over $\Z$ because each changed slot permits multiplication of both vector factors by $p^K$. They lie in the integral module by the coordinate formulas of Lemma~\ref{lem:list}. In particular an integral matrix in the rational span has integral reference coefficients.

Process positive-level words in order. At word $\alpha$, form an integer determinant $d_\alpha$ in reference coordinates. Use the already chosen $C_\beta$ in the earlier positions, $C_*$ in position $\alpha$, and the reference columns in all later positions. Then
\begin{equation}\label{eq:minor}
 d_\alpha=5^{2Ka}b_\alpha
       \prod_{\beta\ \mathrm{earlier}}p_\beta^{2Kh_\beta}\ne0 .
\end{equation}
To see this, complete all unassigned choices provisionally within $\cI$. In the normalized triangular system, replacing the current column by $B$ gives determinant $b_\alpha$ by multilinearity. Reverting later columns to reference columns leaves this coefficient unchanged by forward substitution. The displayed scalars then clear just the columns indicated.

Choose a fresh $p_\alpha\in\cI$ not dividing $d_\alpha$. This is possible at every step. At the end the determinant of the square list $(C_\alpha)$ is
\[
 \Delta=\prod_{h_\alpha>0}p_\alpha^{2Kh_\alpha}.
\]
Replacing column $\alpha$ by $C_*$ gives determinant $d_\alpha$ times the later clearing factors, again by \eqref{eq:minor} and triangularity. This integer is prime to $p_\alpha$ by distinctness. Thus the maximal minors of the $N$ by $N+1$ list have gcd one.

For each square sublist embed its adjugate in $N+1$ rows by inserting a zero row at the omitted position. Multiplying by the full list gives the corresponding determinant times the identity. A B\'ezout combination gives an integral right inverse. Applying it to the reference coordinates of the actual slices produces all third factors by Lemma~\ref{lem:split}. This proves the $N+1$ upper bound, whether or not any integral witnesses exist.

\subsection{Bit complexity}

Here is a finite deterministic version. Use a trial limit $X$ starting at eight and doubling on failure. List the primes $7\le p\le X$ by trial division, using a fixed lexicographic search of triples of nonnegative integers to represent $L_p$. Each root is $O(p)$, so even exhaustive search costs polynomial time in $X$. Use a largest residue class with ties resolved lexicographically. Construct its shears and take the least unused eligible prime at each step. Restart at the next limit if the class is exhausted. The proof of Lemma~\ref{lem:nonzero} used only that the class was nonempty.

Let $L$ be the maximum bit length of the input integers. All constants below can depend on the fixed pencil. The cleared factors and reference coordinates per slot have $O(L+\log X+1)$ bits by fixed polynomial evaluation, the fixed degree bound and the bounded shears. Thus product coordinates have $O(a(L+\log X+1))$ bits. By the determinant expansion each $d_\alpha$ has
\[
 O\bigl(N(a(L+\log X+1)+\log N)\bigr)
\]
bits. This bounds the number of distinct prime divisors as well. Fewer than $N$ additional primes have been used.

For even $X$, if $\pi_0(X)$ counts primes up to $X$, then
\[
 2^X/(X+1)\le \binom{X}{X/2}\le X^{\pi_0(X)} .
\]
The largest binomial coefficient is at least the average. For each prime the exponent in the central coefficient is a sum over powers $p^j\le X$ of differences $\lfloor X/p^j\rfloor-2\lfloor X/(2p^j)\rfloor$, each zero or one. Thus each prime contributes a factor at most $X$. The largest class has size at least $(\pi_0(X)-3)/81$. Since $a\le\log_2 N$, this exceeds the exclusion bound once $X$ reaches a sufficiently large polynomial in $N+L+1$.

All determinants and cofactors can be computed by exact elimination with pivoting~\cite{Bareiss}. For instance, after any nonsingular pivot block the entries of the remaining Schur complement are bordered minors divided by the pivot minor, by block elimination. Thus reduced fractions have polynomial bit length by the same determinant bound. A zero pivot column in the remaining square block certifies singularity if no row exchange works. Extended gcd for two integers permits coefficients bounded by the larger absolute input plus one. Successive combinations for $N+1$ minors therefore add only polynomially many bits. Writing the integral vector factors and multiplying the right inverse by the slice coordinates is polynomial in the dense product size and input bit lengths. This completes Theorem~\ref{thm:main}. The bound does not imply polynomial time in a succinctly specified exponent.

\begin{corollary}[Different relations in different slots]
Choose any finite list of pencils constructed above, possibly starting from different polynomials. In a grouped product of members of the list let $r_\nu$ be the number of slices in slot $\nu$. The rank formula and witness conclusions hold with $N=\prod_\nu r_\nu$, using the corresponding relation at each slot. The algorithm remains polynomial for the fixed list.
\end{corollary}
\begin{proof}
The rigidity proof and the reduction at two were slotwise. Every pencil uses the same switch, so the residue classes at three work simultaneously. Take the largest degree bound among the pencils for clearing denominators, retaining the original odd exponent $2K_\nu-1$ in the terminal cell of slot $\nu$. The proof of Lemma~\ref{lem:dense} uses only its odd parity. The triangular and determinant arguments allow different alphabet sizes, and $a\le\log_2 N$ still holds.
\end{proof}

\section{A polynomial algorithm for disjoint supports}\label{sec:boundary}

We prove Theorem~\ref{thm:disjoint}. In a partial rank-one completion problem, nonzero prescribed entries propagate factor values along a bipartite graph. See Hadwin, Harrison and Ward~\cite{HHW} for the classical completion setting. We need to handle both constant unknown rectangles and the possibility of several nonunit coefficients in a basis.

\begin{proof}[Proof of Theorem~\ref{thm:disjoint}]
Write $B$ for the exceptional slice. The support of each other slice is a nonempty rectangle $I_l\times J_l$, and the slice is its indicator. Call positions outside all rectangles prescribed. The restriction of $B$ to the prescribed positions is nonzero by splitness and the vanishing assumption.

At equality there is an integral simple basis $M_1,\ldots,M_r$. On prescribed positions $M_j=t_jB$ for some integer $t_j$. On each rectangle $M_j$ is constant. Moreover $\gcd_j t_j=1$ since the basis spans $B$. Every $j$ with $t_j\ne0$ gives a rational outer product $M_j/t_j$ equal to the prescribed data and constant on each rectangle. Conversely an integral outer product with these properties can replace $B$ in the slice basis. We show how to get such a replacement whenever equality holds.

\smallskip
\noindent\textbf{Forced nonzero factors.}
Start with a vertex for each row and column. Mark all endpoints of prescribed nonzero entries. In any admissible rational outer product these factor coordinates are nonzero. Whenever a rectangle meets both a marked row and a marked column, its constant is nonzero. Mark all its vertices and identify all its rows with each other, and all its columns with each other. These identifications are forced by cancellation against one nonzero opposite factor. Repeat to closure. Each newly marked vertex has been identified with a previously marked vertex on the same side. Thus every marked class is incident to a nonzero prescribed entry. Reject if a prescribed zero has both endpoints marked.

\smallskip
\noindent\textbf{Rational propagation.}
On the marked classes draw one edge per nonzero prescribed entry, retaining its value as label, even for parallel edges. In each connected component fix one row value to be one. Propagate factor values along a spanning tree by dividing the edge label by the known opposite value. Check the products on all edges, rejecting any discrepancy. These tests are necessary since any rational factorization can be rescaled in a component to have the chosen row value. All products between a row and a column of the same component are therefore uniquely determined, including missing entries.

\smallskip
\noindent\textbf{Integral test.}
Reject if any such internal product $z$ is nonintegral. To see necessity, choose representatives of its two classes. The corresponding entry of $M_j$ is $t_jz$ for every $j$ with $t_j\ne0$. Hence $t_jz$ is integral for all $j$, and B\'ezout forces $z$ to be integral. We need no uniqueness of products across components.

If all tests pass, each component gives an integral matrix of rational rank one. Divide any nonzero column by the gcd of its entries to obtain a primitive integral vector. All columns are rational multiples of that vector, and an integral linear combination of its entries is one, so each multiplier is integral. This factors the component integrally. Concatenate the row and column factors separately, repeat coordinates on the identified vertices and put zero on unmarked vertices. Every prescribed nonzero is respected. Each prescribed zero has an unmarked endpoint. Activated rectangles are constant by the identifications, and each inactive rectangle has an entire side unmarked. This gives the promised replacement.

Closure activates each rectangle at most once. Every propagated value is a quotient of products of labels on a simple tree path, hence has polynomial bit length. All checks, gcd operations and the construction of a basis have polynomial bit cost.
\end{proof}

\begin{corollary}
For fixed slices consisting of independent matrix units, the exceptional slice may be arbitrary under the splitness promise. In particular, if every fixed slice has just one nonzero entry equal to one, equality at the split threshold is tractable.
\end{corollary}
\begin{proof}
Subtract multiples of the units to clear those positions in $B$. This invertible integral change in the third mode preserves rank and splitness. Apply Theorem~\ref{thm:disjoint}.
\end{proof}

\begin{example}
Consider
\[
 B=\begin{pmatrix}2&1\\1&0\end{pmatrix},\qquad F=E_{22}
\]
with indices starting at one. Reading $(1,2)$ and $(2,2)$ splits the flattening. The graph forces the missing entry to be $1/2$. Multiplying the rational completion by two would make it integral, but every nonzero exceptional coefficient would have to be even. The tensor has integral rank three and rational rank two.
\end{example}

Consequently two separate bounds in Theorem~\ref{thm:main} are tight under the respective promises. Reducing the maximum support size of the fixed binary slices from two to one allows the unit argument. Reducing maximum multiplicity in the third direction from two to one gives disjointness even for large rectangular supports.

\section{A second boundary from the dimensions}\label{sec:twofull}

The reserved row and column make all three flattenings split, but only one has as many columns as the target rank. We show why this distinction matters. For background on the connection of tensor rank to commuting matrices see Koiran~\cite{Koiran}. The issue over the integers is whether the projections from simultaneous diagonalization preserve the given lattice.

\begin{theorem}\label{thm:twofull}
Let $T$ have integral format $r\times n\times r$, with split third flattening and first flattening of rational rank $r$. Then the following are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Rk_\Z(T)=r$.
\item $\Rk_{\Z_{(p)}}(T)=r$ for every prime $p$, where $\Z_{(p)}$ consists of fractions with denominator prime to $p$.
\end{enumerate}
There is a deterministic polynomial-time algorithm for deciding these conditions.
\end{theorem}

\begin{proof}
Write $M(v)$ for the $r\times n$ matrix obtained by combining the slices with coefficients $v\in\Q^r$. For each $1\le j\le n$ let the $r\times r$ matrix $A_j$ send $v$ to column $j$ of $M(v)$. Put
\[
 A(t)=\sum_{j=1}^n t^{j-1} A_j .
\]
If either condition holds there is a rational simple basis $M(v_i)=x_i y_i\tr$. The $x_i$ span $\Q^r$ since the columns of the slices span $\Q^r$ by the first flattening hypothesis. Thus the $x_i$ form a basis. The determinant of $A(t)$ is a nonzero constant times the product of the $r$ nonzero polynomials $\sum_j (y_i)_j t^{j-1}$. This follows by applying $A(t)$ to the basis $v_i$. Consequently one of the integers $0,\ldots,r(n-1)$ makes $A(t)$ invertible. Reject if none does.

Fix such a value $t_0$, write $A=A(t_0)$ and put $B_j=A^{-1}A_j$. For nonzero $v$ we have
\[
 \operatorname{rank}_{\Q} M(v)=1
 \quad\Longleftrightarrow\quad
 B_jv=\lambda_j v\quad(1\le j\le n)
\]
for some rational scalars $\lambda_j$. Indeed $Av\ne0$ is a combination of the columns of $M(v)$, so those columns must all be multiples of $Av$, and conversely.

Form the nonzero joint eigenspaces for the distinct rational eigenvalue tuples. They form a direct sum, since successive distinctions of eigenvalues split a space into independent subspaces. Reject if they do not span $\Q^r$. Write $P_\lambda$ for projection onto each space along the sum of the others. We claim that the remaining test is simply
\begin{equation}\label{eq:lattice}
 P_\lambda\in\operatorname{Mat}_r(\Z)\quad\text{for every tuple }\lambda .
\end{equation}

Condition (a) implies (b) by extension and splitness. Under (b), Lemma~\ref{lem:split} gives a basis of the coefficient lattice $\Z_{(p)}^r$ whose vectors all belong to joint eigenspaces over $\Q$. Each projection keeps or kills each basis vector. Thus each projection has entries in every $\Z_{(p)}$, hence in $\Z$ by reducing fractions. This proves necessity even when joint eigenspaces have dimension larger than one.

Conversely, \eqref{eq:lattice} splits $\Z^r$ into the direct sum of the images $P_\lambda\Z^r$. Each has an integral basis. Indeed for any subgroup of $\Z^r$ its first coordinates form a subgroup of $\Z$. If that subgroup is nonzero, lift its positive generator and split off this vector, then proceed on the kernel by induction. If zero, proceed directly on the remaining coordinates. The union of the resulting bases gives a basis of $\Z^r$ consisting of joint eigenvectors. Each corresponding $M(v)$ is integral of rational rank one, hence factors integrally by the primitive-column argument of Section~\ref{sec:boundary}. Lemma~\ref{lem:split} proves (a).

For the algorithm, use polynomial-time univariate factorization over $\Q$~\cite{LLL} on the characteristic polynomials to list rational eigenvalues. Starting with $\Q^r$, intersect each surviving space with each eigenspace of the next $B_j$, dropping zero intersections. At most $r$ nonzero spaces survive at any stage by directness. To bound bit lengths, compute each intersection anew as the kernel of the stacked equations $B_j-\lambda_j I$ for the tuple so far. The initial powers of $t_0$ have polynomial bit length. Characteristic polynomials can be computed by interpolation at $r+1$ integers using determinants, and rational roots have polynomial bit length by clearing denominators and the rational root test after removing zero roots. Exact elimination gives bases of polynomial bit length by the minor bounds of Section~\ref{sec:patch}. One change of basis and its inverse compute all projections and permit the entry tests.
\end{proof}

Thus a tensor with three split flattenings having the local ranks of Theorem~\ref{thm:main} and a strictly larger integral rank must have both other flattening ranks strictly below $r$. Indeed they are at most $r$ by rational rank, and when all three flattenings split their ranks are their mode dimensions. Interchanging the first two modes covers either possible tie. In particular the proposed gap cannot occur on a cubic tensor with all three flattenings split at the side length.

\begin{example}
The projection test is substantive even when every flattening splits. Use the $2\times2\times2$ tensor with slices $I_2$ and $\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$. Each flattening has two disjoint nonzero binary columns. The two simple directions in coefficient space are $(1,1)$ and $(1,-1)$, since the determinant of a combination is $v_1^2-v_2^2$. Their projections have denominator two. The rank is two over $\Q$ and over $\Z_{(p)}$ for odd $p$, but exceeds two over $\Z_{(2)}$ and $\Z$. It is three there, since $E_{11},E_{22}$ and the all-ones matrix span both slices.
\end{example}

\section{One pencil for decisions, witnesses and height}\label{sec:universal}

Here we specify a single relation to which all the following statements apply simultaneously. Fix an effective programming language with a universal simulator, and let $\varphi_i(j)$ be the natural number returned by program $i$ on input $j$ when it halts. Also let $S_i$ be the set of natural numbers printed by program $i$ run as an enumerator on empty input. Either convention may be implemented by simulating a machine and recording its output. Every partial computable function and every c.e.\ set occur under the respective conventions.

Use a single output $b$ and set
\begin{align*}
 \cP_{2^{i+1}(2j+1)}&=\{\varphi_i(j)\}\quad\text{if the computation halts},\\
 \cP_{2^{i+1}(2j+1)}&=\varnothing\qquad\quad\text{otherwise},\\
 \cP_{2i+1}&=\{0\}\cup\{n+1:n\in S_i\}.
\end{align*}
The parameters $i,j$ run through $\N$. These rules partition the positive inputs by unique factorization and give a c.e.\ relation by parallel simulation. Use the same $T$ and $r$ from Theorem~\ref{thm:main} for this relation throughout.

\subsection{Two kinds of decision problem}

Define $d(j)=2^{j+1}(2j+1)$. For every $a\ge1$,
\begin{equation}\label{eq:diagonal}
 \Rk_\Z\bigl(\powr{T(d(j))}{a}\bigr)=r^a
 \quad\Longleftrightarrow\quad \varphi_j(j)\text{ halts}.
\end{equation}
For completeness, the diagonal halting problem is enumerable by simulation. A decider would yield a program that on $j$ halts precisely when the decider predicts divergence on $j$, contradicting its behavior at its own index. Given an enumerator of a set and a number $n$, effectively write a program ignoring its input and halting when $n$ is listed. Its index reduces membership to diagonal halting. This proves completeness, in the classical setting of Turing~\cite{Turing}. The larger rank case is co-c.e.-complete. There are arbitrarily large even parameters with failure and the next odd parameter always succeeds. Their ranks differ by one at every power.

On odd inputs equality is known. Consider the question whether some length-$r^a$ decomposition has positive decoded output in its first slot. Theorem~\ref{thm:main}(iii) makes this equivalent to $S_i\ne\varnothing$. It too is c.e.-complete, by printing a zero exactly when a given simulation halts. More precisely, for any computable predicate $P(n)$ one may enumerate its counterexamples. Then the positive outputs attainable among shortest decompositions are exactly the numbers $n+1$ for which $P(n)$ fails. By choosing an even input coding the search for any counterexample, the assertion $\forall n\,P(n)$ is also equivalent to a single strict rank lower bound.

\subsection{A uniform lower bound on optimal factor sizes}

Define the height of a decomposition to be the maximum absolute value of an entry of any of the three vector lists. Let $H_a(M)$ be the maximum over $1\le e\le M$ with nonempty fibre of the minimum height at length $r^a$ for $\powr{T(e)}{a}$. Take an empty maximum to be zero.

\begin{proposition}\label{prop:height}
For every total computable $g:\N\to\N$, for all sufficiently large $M$ there is a single successful $e\le M$ at which every length-$r^a$ decomposition has height greater than $2^{g(M)}$ simultaneously for all $a\ge1$. In particular $\inf_{a\ge1}H_a(M)$ eventually dominates every total computable function.
\end{proposition}
\begin{proof}
Choose an index $i$ of a program returning
\[
 b(j)=1+2^{2\max\{g(n):\,0\le n\le(j+1)^2\}} .
\]
For large $M$ take the largest $j$ with $e=2^{i+1}(2j+1)\le M$. We have $M<2^{i+1}(2j+3)$, so $(j+1)^2\ge M$ eventually. At every power the first slot of the normalized distinguished matrix has a specified entry equal to $2b(j)$. Before normalization its absolute value is the same. It is the product of two vector entries, so the height is at least $\sqrt{2b(j)}>2^{g(M)}$.
\end{proof}

This growth phenomenon is related to maximization over terminating computations as in Rad\'o~\cite{Rado}. Even the bit length of a required entry can escape every computable bound on the worst successful input. In contrast, the extra term in Section~\ref{sec:patch} always permits factors of polynomial bit length in the expanded size.

\subsection{Exact approximation thresholds}

Fix $a$ and let $N=r^a$. Among total algorithms estimating $R=\Rk_\Z(\powr{T(e)}{a})$ on all positive inputs, the best uniform additive error is $1/2$. The best symmetric multiplicative factor, meaning $R/c\le y\le cR$, is $\sqrt{(N+1)/N}$. The best ratio for outputting an actual integral decomposition is $(N+1)/N$.

Indeed the constants $N+1/2$ and $\sqrt{N(N+1)}$ achieve the first two guarantees if exact algebraic estimates are allowed. Any strictly better guarantee separates the two cases at the corresponding midpoint, contradicting \eqref{eq:diagonal}. Even a computable real estimate can be compared with the midpoint by refining approximations when equality is excluded. For actual decompositions Section~\ref{sec:patch} attains the ratio. A strictly better one forces length $N$ on every successful input, deciding the question by counting terms.

\subsection{One input independent at every positive power}

Fix effective arithmetic sentences expressing strict rank comparisons with concrete tensors, for instance by quantifying over lists of signed integers and testing the entry equations. In this paragraph independence means unprovability of a sentence and of its negation in a specified theory.

\begin{proposition}
Let $\mathcal T$ have an effective enumeration of its theorems and be sound on these comparisons and their negations. There is a single $j$, depending on $\mathcal T$, such that for every standard $a\ge1$ the sentence
\[
 \Rk_\Z\bigl(\powr{T(d(j))}{a}\bigr)>r^a
\]
is true and independent of $\mathcal T$.
\end{proposition}
\begin{proof}
Write a program which on input $x$ enumerates theorems of $\mathcal T$ and the displayed sentences with $x$ in place of $j$, dovetailing over positive powers. Halt, returning zero, if the two lists have any string in common. Let $j$ be its index. If it halts on $j$, equality holds at all powers by \eqref{eq:diagonal}, contrary to soundness at the power found. Hence it never halts on $j$. Every displayed sentence is true, none can have been proved, and soundness rules out proofs of their negations.
\end{proof}

This is an external diagonal argument. It requires no proof of soundness inside the theory and gives no explicit small independent array. For a different question concerning formal proofs of algebraic circuit lower bounds in bounded arithmetic, see Garlik et al.~\cite{Garlik}.

\section{Finite examples and remaining questions}\label{sec:examples}

\subsection{The square equation revisited}

For the polynomial of Example~\ref{ex:square}, one implementation of the copy and path choices has the following sizes. The many free cells account for most of the slices.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Quantity&Value\\
\midrule
Degree bound $K$ &3\\
Wires &138\\
Signed paths &277\\
Format &$736\times434\times318\,261$\\
Nonzero entries for $e>0$ &$319\,727$\\
Two-pivot determinant after B\'ezout &64\\
\bottomrule
\end{tabular}
\end{center}
For instance the two minors in Proposition~\ref{prop:two} have gcd $64$ at $K=3$. Theorem~\ref{thm:main} gives rank $318\,261$ at $e=9$ and $318\,262$ at $e=2$. The mixed product for inputs $(9,2)$ has rank $(318\,261)^2+1$, although over every field the last term can be saved.

An exact arithmetic check of this example verified the three left inverses, tested $134$ lifted assignments for $e=1,2,4,9,11,25$, rejected six false square witnesses and checked the two one-sided linear systems of Lemma~\ref{lem:rigid} at two points. We also tested Lemma~\ref{lem:dense} on all $318\,260$ pivot-zero basis elements for $(e,p)=(2,7)$ and $(9,11)$. Each group of additions had a common row or a common column. In both tests all coordinates of the difference were nonzero after the changes and expanding the new basis recovered the original difference modulo three.

A separate check used the full lattice of two-by-two matrices as a small model of Section~\ref{sec:patch}. At two and three slots the lists had $17$ and $65$ maximal minors respectively. In both cases their gcd was one and the computed right inverse recovered every reference column. The small model already has a simple basis. It tests the construction of generators only. No finite experiment is used to deduce the general rank lower bound.

\subsection{Counting the slices}

There is a short independent check on the dimensions. If $u$ is the number of wires, there are $5+u$ ordinary rows and $4+u$ ordinary columns. Write $s,t$ for the respective numbers of slack indices and $b$ for the number of signed paths, including singletons. Then
\[
 m=5+u+s,\qquad n=4+u+t,\qquad
 r=mn-s-t-1-b .
\]
The slack zeros remove $s+t$ cells. The exceptional pair and each path cost one further basis element relative to the number of cells. If the paths have $h_1,\ldots,h_b$ cells, the total number of nonzero entries for positive input is
\[
 r+1+\sum_{\ell=1}^b(h_\ell-1).
\]
Indeed precisely the exceptional slice and the edge slices contribute a second entry. For the displayed example $s=593$, $t=292$ and the paths have $1\,465$ edges in total.

For a circuit with $g$ gates, inputs and tests counted together, using binary arithmetic gates, the copy convention consumes $O(g+K)$ wires. Each gate or tie uses boundedly many cells and each connection boundedly many fresh indices. Thus $m,n=O(g+K)$ and $r=O((g+K)^2)$. The dependence on $K$ matters for circuits computing high powers by repeated squaring.

\clearpage
\subsection{Questions}

\noindent\textbf{Format.} The size above is for a decidable illustration. The universal pencil depends on a polynomial representing a universal relation, and we make no claim of small dimensions for it. How small can a format be if the exceptional slice is required to have just two entries and the flattening must split uniformly? By Theorem~\ref{thm:twofull}, $r$ must exceed both $m$ and $n$ for a local failure of descent in this format. How small can the two differences be?

\medskip
\noindent\textbf{Offsets on disjoint rectangles.} The algorithm of Section~\ref{sec:boundary} uses vanishing of the exceptional slice on each fixed rectangle, or a constant there that can be cleared. For a nonconstant offset the rational products in that rectangle need only differ by specified amounts. The cancellation step forcing equal coordinates can fail. It would be useful to determine the complexity of equality at the split threshold in this setting.

\medskip
\noindent\textbf{Powers.} The product argument used a common residue class of normalized matrices and a simple change of basis making every difference coordinate nonzero. Is there a condition on a general split slice module, formulated without a particular choice of basis, which guarantees an additive bound of one for all its powers?

To make the question precise, let $W$ be a direct summand of an integral matrix space, free of rank $r$. Suppose $W$ has a basis with $r-1$ simple elements and a last element of matrix rank two, and $W\otimes\Z_{(p)}$ has a simple basis for every prime $p$. Must the module $W^{\otimes a}$ in grouped indices lie in the span of $r^a+1$ integral simple matrices for every $a$? For this formulation the spanning matrices may lie outside the module. In Section~\ref{sec:patch} all of them lie inside it. The distinction matters because at length greater than the flattening rank Lemma~\ref{lem:split} no longer forces membership.

\clearpage
\phantomsection
\end{document}